\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Seven segments in four dimensions]{The convex hull of seven connected segments\\ in four dimensions}
\begin{abstract}
For seven segments of fixed quadratic mean length in four-space
we determine the sharp upper bound on the volume of the convex
hull of a connected placement. Equal lengths attain the bound.
For prescribed lengths in an explicit neighborhood of equality,
an injective convex polygonal arc is optimal. The proof uses
complementary three-forms, a bound on the distance of a signed
array from the decomposable cone, and an exact finite check of
end removals for paths.
\end{abstract}
\maketitle

\section{The result}

For positive lengths $l_0,\ldots,l_6$ let $M(l)$ be the largest
four-dimensional volume of the convex hull of a connected union
of seven segments of those lengths. The segments can meet at
interior points. Write $C(l)$ for the corresponding maximum among
injective nonnegative convex polygonal arcs, meaning that all
increasing five-tuples of vertices have nonnegative affine
determinant and some have positive determinant. We use
\[
 R^2=\frac17\sum_i l_i^2,\qquad P=\prod_i l_i,\qquad
 B=7\cot^2(\pi/7),\qquad b=\frac{632}{21}.
\]

\begin{theorem}\label{main}
For every positive list one has
\begin{equation}\label{bound}
 24M(l)\le \max\left\{24C(l),\, (7R^2/4)^2\sqrt b\right\}
 \le (7R^2/4)^2\sqrt B .
\end{equation}
The last bound is sharp for equal lengths. Moreover $M(l)=C(l)$
whenever
\begin{equation}\label{condition}
 (P/R^7)^{8/7}\ge b/B .
\end{equation}
\end{theorem}

This gives a case of Gori's Conjecture 1.9 \cite{G} in dimension
four, beyond the range of the universal signing argument
\cite{A}. See \cite[Section II.4]{K} for the setting.
The value $C(l)$ is independent of the order of the lengths
by \cite{C}. We use that formula only on the convex side of the
comparison. A connected placement may branch, and even a path may
have step determinants of both signs.

The estimate for paths uses a finite computation. The estimate
for branching trees below does not require enumeration. Both
arguments use the fact that a four-form in seven variables can
be treated as a three-form. The same number $B$ appears in the
spatial seven-segment problem \cite{S}, but the projections
here require a third level of end removals.

\section{Complementary forms}

Index coordinates from zero. Let $A$ be the matrix of seven edge
vectors in $\mathbb R^4$, with columns in a fixed order. Given
coefficients $c_I$ on the four-subsets, let $F$ be the three-form
on $\mathbb R^7$ whose increasing coefficients are $f_J=c_{J^c}$.
Write $\|F\|_*$ for the maximum of the absolute value on an
orthonormal triple. Then
\begin{equation}\label{complement}
 \left|\sum_I c_I\det A_I\right|\le
 \sqrt{\det(AA^t)}\,\|F\|_*
 \le (7R^2/4)^2\|F\|_* .
\end{equation}
To see this, first orthogonalize the rows, the dependent case
being trivial. Complete the orthonormal rows to an orthogonal
matrix. The complementary three-row minors agree with the
four-row minors up to a common sign and the factor
$(-1)^{\sum_{j\in J}j}$. Changing the sign of every odd column
of the three-row frame absorbs these factors. The trace bound
gives the second inequality.

A support of at most thirty coefficients of absolute value at
most one gives $\|F\|_*^2\le30$ by Cauchy--Schwarz and
Cauchy--Binet. We need to go one term further. Use the Euclidean
norm on alternating forms for which the increasing coordinate
forms are orthonormal.

\begin{lemma}\label{slice}
Let $T$ be a two-form in six variables with $h$ of its fifteen
increasing coefficients zero and the others equal to $\pm1$.
For every simple two-form $U$, including zero,
\[
 \|T-U\|^2\ge 1-\frac{5h}{14}.
\]
\end{lemma}
\begin{proof}
Write $x\ge y\ge z\ge0$ for the squared coefficients in an
orthogonal skew normal form, so $x+y+z=15-h$.
The largest absolute pairing with a simple unit two-form is
$\sqrt{x}$ by the operator norm. Projection onto the line of
$U$ therefore gives $\|T-U\|^2\ge y+z$.

The squared norm of $T\wedge T/2$ is $xy+xz+yz$ in this normal
form. In the original coordinates each four-set contributes
the square of a Pfaffian
\[
 T_{ij}T_{kl}-T_{ik}T_{jl}+T_{il}T_{jk}.
\]
If all six pairs are present, this is the square of an odd
integer. With no missing pair we have fifteen such four-sets.
One missing pair belongs to six four-sets, leaving nine.
Two missing pairs lie together in at least one four-set, so
at most eleven four-sets are lost, leaving at least four.
Consequently
\[
 (15-h)(y+z)\ge xy+xz+yz\ge
 \begin{cases}15&h=0,\\9&h=1,\\4&h=2.\end{cases}
\]
These give the stated bound, which is automatic for $h\ge3$.
\end{proof}

\begin{lemma}\label{support}
If $F$ has thirty-one increasing coefficients equal to signs
and four zeros, then $\|F\|_*^2\le b$.
\end{lemma}
\begin{proof}
Take a unit simple three-form $Z$ and set $a=\langle F,Z\rangle$.
Contraction of $aZ$ by a coordinate vector is simple or zero.
Indeed one may choose a basis for its supporting three-space
with two vectors perpendicular to the contracting vector.
In the slice at $i$, count missing pairs on the remaining six
coordinates by $h_i$. Each missing triple contributes to three
slices, so $\sum_i h_i=12$. Each squared error is likewise
counted three times. Lemma~\ref{slice} gives
\[
 3(31-a^2)=3\|F-aZ\|^2
 \ge 7-\frac{5\cdot12}{14}=\frac{19}{7}.
\]
Rearranging and maximizing gives $a^2\le632/21$.
\end{proof}

\section{Three successive projections}

We recall the geometric argument to specify precisely which
coefficients the test must handle. First choose a spanning tree
of the intersection graph of the seven segments. For each
adjacency mark a meeting parameter on each of the two segments.
For fixed directions the marks determine the placement up to
translation. Changing one mark translates the segments on one
side of the corresponding cut as a group. Hull volume is convex
in this parameter. In fact, project perpendicular to the motion.
The projection is constant, and at a fixed point of it the upper
and lower heights are the maximum and minimum of affine functions
over the fixed set of convex combinations of projected endpoints
giving that point. Integrate their difference over the projection.
Thus one may move each mark to a maximizing endpoint. The result
is an abstract tree of seven edges attached by endpoints, allowing
additional coincidences. It suffices to prove the upper bound for
these trees.

Suppose $K$ is a polytope in $m$ dimensions and $p\in K$.
Adjoining $p+v$ increases its volume by at most
$\|v\|/m$ times the volume of the projection onto $v^\perp$.
Indeed each visible facet contributes a pyramid whose height
is at most the positive part of the outward normal component
of $v$. The facets facing $v$ have disjoint projected interiors.
Approximation gives the degenerate case.

Remove a leaf edge $h$ of the four-dimensional tree. The preceding
inequality bounds its contribution to $24$ times volume by its
length times $6$ times the projected three-dimensional hull
volume of the remaining tree. In that projection successively
remove leaves $k$. In each resulting planar projection remove
leaves $j$. The final projected width is a difference of two
vertex coordinates. It is the projection of the sum along a
simple path $J$ between the vertices. Multiplying by the three
successive projected lengths gives the group bound
\begin{equation}\label{group}
 \left|\sum_{i\in J}\epsilon_i\det(a_i,a_j,a_k,a_h)\right|,
\end{equation}
where $\epsilon_i$ orients the traversed edge along the path.
This determinant identity is Gram--Schmidt in reverse removal
order. We may work with generic steps first and pass to limits.
Each lower-dimensional removal order starts afresh for each
higher-dimensional removal. Before restricting to $J$, every
four-subset occurs exactly once, since its first removed edge
at each of the three levels specifies its group.

If the original tree branches, fix a tripod of three incident
edges. At every level prune leaves outside the tripod first.
Consider each of the four triples among the other four edges.
Its first removal in dimension four, next in dimension three,
and last in dimension two leave the tripod intact. Some tripod
edge is absent from the simple path in \eqref{group}. We lose
one term for each of these four distinct triples, since the
omitted four-set consists of that triple and one tripod edge.
Taking the remaining terms in absolute value leaves at most
thirty-one signed determinants. By \eqref{complement} and
Lemma~\ref{support} this proves the stronger bound
$24V\le(7R^2/4)^2\sqrt b$ for branching trees of hull volume $V$.

For a path orient edges forward. End removals leave intervals
throughout. For fixed $h,k,j$ the remaining indices $i$ lie on
the same side of each removed index. Thus sorting the determinant
in \eqref{group} has constant parity throughout the group, and
the path $J$ is traversed in a single sense. Its absolute sum
is bounded by the greater of the positive mass and absolute
negative mass of the increasing determinants in that group.
In each mixed group retain one sign class and discard the other.
For an upper bound we must handle both possibilities, independently
across groups. The retained determinants are taken with their
own signs as coefficients, so the resulting sum is nonnegative.

\section{The interval calculation}

For a signed three-form as above let
\[
 G_{uv}=\sum_{s<t} f_{ust} f_{vst},
\]
using alternating extension and zero for repeated indices.
If $G$ has at most two eigenvalues greater than $30$, then
$\|F\|_*^2\le30$. Every three-space contains a unit vector $u$
in the span of the eigenvectors with eigenvalues at most $30$.
Complete $u$ to an orthonormal basis $u,v,w$ of the three-space.
Pairing the contraction by $u$ with the unit bivector $v\wedge w$
gives $|F(u,v,w)|^2\le u^tGu\le30$.

\begin{lemma}\label{finite}
For any nonconstant assignment of signs to the increasing
four-subsets of seven ordered indices one can choose end
removals so that every retained form either has support at
most thirty-one or passes the preceding matrix test.
\end{lemma}
\begin{proof}[Computer-assisted proof]
The search uses integer arithmetic. The source file is
\texttt{item20\_four.cpp}. Bits index the complementary triples
in lexicographic order. Simultaneous reversal of signs allows
the last bit to be fixed positive. At a partial assignment
the cost $m(I,j,k,h)$ is the smaller of the two known sign
counts on the four-sets $\{i,j,k,h\}$ for $i\in I$.
This is a lower bound on omissions for every completion.

Writing $\partial I$ for the two ends, compute
\begin{align*}
 D_{kh}(I)&=\max_{j\in\partial I}
  \{m(I-j,j,k,h)+D_{kh}(I-j)\},\\
 S_h(I)&=\max_{k\in\partial I}\{D_{kh}(I-k)+S_h(I-k)\},\\
 T(I)&=\max_{h\in\partial I}\{S_h(I-h)+T(I-h)\}.
\end{align*}
Here $I-j$ removes the indicated end. The recursions stop
with zero at interval sizes two, three and four respectively,
since groups of one term have zero cost. Induction shows
that the computed cost is attainable by end removals.
As soon as a cost of four is reached one may prune the branch.
Otherwise branch on the highest unassigned bit, positive first.

At a complete surviving word, reconstruct the maximizing choices.
For each mixed group drop either all positives or all negatives.
There are at most three such groups. For each resulting form
with fewer than four omissions construct $H=G-30I_7$ and compute
the descending coefficients of $\det(tI_7-H)$ by
\[
 c_0=1,\qquad
 c_k=-\frac1k\sum_{j=1}^k c_{k-j}\operatorname{tr}(H^j).
\]
Accept if there are at most two changes of sign ignoring zeros,
by Descartes' rule. The absolute row sums of $H$ are at most
$30+6\cdot10=90$. Hence the powers through degree seven have
absolute row sums at most $90^7$. Using
$|c_i|\le\binom7i90^i$ from the eigenvalue bound, the absolute
partial sums in the recursion are bounded by
$7\cdot2^7\cdot90^7<2^{63}$. Divisibility is checked.

First resolve every tie to the left. If a retained form fails,
retry the word with all other combinations of tie rules,
in increasing binary order with the low bit for the plane,
the next for space, the high bit for dimension four, and a
set bit choosing the right end. A rule is successful only if
it passes every retention choice for the word. The counts include
tests made in unsuccessful attempts.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Count\\
\midrule
Search nodes & $157\,587$\\
Full words covered by pruning & $17\,179\,860\,702$\\
Survivors at costs $0,1,2,3$ & $1,\ 35,\ 625,\ 7821$\\
Words requiring a retry & $11$\\
Support tests ending at size at most thirty-one & $29\,298$\\
Matrix tests & $34\,609$\\
\bottomrule
\end{tabular}
\end{center}

The pruned and surviving counts sum to $2^{34}$. The single
cost-zero word is constant. Every other survivor passes with
one of the eight rules.
\end{proof}

\section{Attainment}

\begin{proof}[Proof of Theorem~\ref{main}]
By \eqref{complement} we obtain
$24V\le (7R^2/4)^2\sqrt b$ for branching trees and paths with
both signs. Continuity extends this to degenerate configurations
of these types, since two strict opposite signs persist under
perturbation. If all nonzero path determinants have one sign, the
sum of their absolute values equals the absolute signed sum. The latter
is at most $24C(l)$ by the signed-sum bound of \cite{C}, for
any order. This proves the first inequality.

For clarity, the convex comparison from \cite{C} gives
\[
 24 C(l)\le (7R^2/4)^2\sqrt7\cot(\pi/7).
\]
Indeed evaluate the signed sum after dividing the step matrix
by $\sqrt{7/4}\,R$. The normalized squared row norms sum to
four. The comass for the all-ones four-form equals that of the
all-ones three-form by complementary minors, and the latter
equals $\sqrt7\cot(\pi/7)$ by the frequency formula in \cite{C}.
To check the strict gap set $x=\cot^2(\pi/7)>1$. Expanding
$\sin(7t)$ at $t=\pi/7$ gives $f(x)=7x^3-35x^2+21x-1=0$.
But $f(43/10)<0$ and
\[
 f(x)-f(43/10)=(x-43/10)(7x^2-49x/10-7/100),
\]
so $B>301/10>b$.

For an explicit attaining frame take the three orthonormal rows
on $j=0,\ldots,6$ given by
\[
 1/\sqrt7,\qquad\sqrt{2/7}\cos(2\pi j/7),\qquad
 \sqrt{2/7}\sin(2\pi j/7).
\]
This is the maximizing three-frame of \cite{S}. Take orthonormal
rows spanning its complement, multiply column $j$ by $(-1)^j$,
and orient the rows to make every increasing four-minor positive.
All column norms are $\sqrt{4/7}$ by orthogonality. Multiplying
by $\sqrt{7/4}$ gives unit steps and attains the all-ones bound.
Positive rescaling of the steps preserves positivity, hence gives
an injective convex arc by the block determinant and interval
argument in \cite{C}.

The unit four-minors are cyclically invariant in absolute value
by the complementary three-minors. Normalize these positive
weights to sum to one. Each index has combined weight $4/7$.
Thus rescaling to lengths $l_j$ and applying weighted
arithmetic--geometric means gives
\[
 24 C(l)\ge (7/4)^2\sqrt B\,P^{4/7}.
\]
Under \eqref{condition} this dominates the second term in the
maximum in \eqref{bound}.
\end{proof}

The result concerns the existence of a maximizing convex arc.
It does not classify all maximizing placements. For disparate
lengths outside \eqref{condition}, the first inequality of
\eqref{bound} still gives equality with $C(l)$ whenever the
convex optimization in \cite{C} reaches the comparison threshold.

\medskip
\noindent\textit{Formal verification.}
The Lean file \texttt{Item20Four.lean} verifies the signed
matching inequality, the two-set coverage estimate, the local
and summed loss calculations under the displayed numerical
hypotheses, and the strict trigonometric comparison. The exterior
algebra and geometry are written arguments. The interval
certificate is a separate C++ calculation.

\paragraph{Reproduction.} The C++17 program is available in the \href{https://github.com/pragyaangaur/discrete-geometry/blob/157a0e17dcf9bb44ddcbc8b9b6ddd0081a180ecc/results/code/item20_four.cpp}{source repository}. Compile with assertions enabled.

\end{document}